\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks,pdfusetitle]{hyperref}
\usepackage[a4paper,margin=20mm]{geometry}
\newtheorem{theorem}{Theorem}
\newcommand{\inv}{\operatorname{inv}}
\newcommand{\U}{\mathcal U}
\title{The permuton limit of uniquely sorted permutations avoiding 231}
\author{\href{https://orcid.org/0009-0009-5145-5279}{Davide Colleluori}}
\hypersetup{pdfauthor={Davide Colleluori}}
\date{\vspace{-1em}}

\begin{document}
\maketitle
\begin{abstract}
We prove that the permuton of a uniform uniquely sorted $231$-avoiding
permutation of odd length converges in probability to the diagonal permuton.
The mean number of inversions is subquadratic. We obtain this estimate by
combining a stack-reading recurrence with Lagrange inversion and a
telescoping bound for its binomial weights. An accompanying Lean development
verifies the result on actual permutations.
\end{abstract}

\section{Statement}
West's stack-sorting map $s$ sends the empty word to itself and satisfies
$s(LMR)=s(L)s(R)M$ when $M$ is the largest letter. A permutation is uniquely
sorted when it has exactly one preimage under $s$. Write $\U_m$ for the
uniquely sorted permutations of length $N=2m+1$ with no triple $i<j<k$
satisfying $\pi_k<\pi_i<\pi_j$.

For a permutation $\pi$ of length $N$, its permuton $\mu_\pi$ places mass
$1/N$ uniformly in each cell
$[(i-1)/N,i/N]\times[(\pi_i-1)/N,\pi_i/N]$. Let $\Delta$ be the law of
$(X,X)$ for $X$ uniform on $[0,1]$. Defant posed a limit question for the
permutations with exactly one preimage, including pattern-restricted classes,
at the Oberwolfach workshop \cite[Problem~8, p.~287]{workshop}. We treat the
restriction to $231$-avoidance.

Defant gave a bijection between this class and Tamari intervals of
semilength $m$ \cite[Section~6]{defant}. In a uniform Tamari interval,
Chapuy showed that the height at a uniformly chosen vertex of either path
has scale $m^{3/4}$ \cite{chapuy}. Here we estimate the inversion statistic
directly on the permutations.

\begin{theorem}\label{main}
Let $\Pi_m$ be uniform on $\U_m$. Then
\[
 \frac{\mathbb E\inv(\Pi_m)}{(2m+1)^2}\longrightarrow 0,
 \qquad
 \mu_{\Pi_m}\longrightarrow\Delta
\]
with the second convergence in probability for the weak topology on
probability measures.
\end{theorem}

\section{Stack reading and generating functions}
Decreasing plane binary trees give the fibers of $s$. The inorder word
determines the tree by splitting at the maximum. The postorder word of the
tree is the image under $s$ of its inorder word.

Read a word of distinct letters from left to right using a stack of completed
decreasing full binary trees. Push a leaf at the first letter and after each
descent. At any other letter $x$, pop the two top trees, make them the right
and left children of $x$ in that order, and push the result. The reading
fails if two trees are unavailable or either root is larger than $x$.
The empty reading has height zero. A word is \emph{admissible} when the
reading succeeds.

A nonempty permutation has a unique preimage exactly when the reading ends at height
one. To see one direction, use the characterization by Defant, Engen and
Miller \cite[Proposition~3.3]{dem}, restated in \cite[Theorem~1.1]{defant}.
A uniquely sorted word has length $2m+1$ and $m$ descents.
In any tree with this postorder, the first letter and each letter after a
descent must be leaves, as an internal node follows a smaller child root.
There are $m+1$ forced leaves. A binary tree with $2m+1$ vertices has at most
$m+1$ leaves, with equality only when each internal node has two children.
The reading reconstructs the resulting tree from these fixed arities.
Conversely, if a reading ends with one tree and has $m$ joins, then it had
$m+1$ pushes, so the word has length $2m+1$ and $m$ descents. The same leaf
count forces the arities of every tree in its fiber. The reconstruction
therefore gives the only preimage. Lean proves the stack-reading criterion
directly for every positive size in \texttt{Defant231.lean}.

In a $231$-avoiding word $LMR$ split at its maximum, all labels in $L$ are
smaller than all labels in $R$. Conversely, two standardized avoiders give
exactly one such word at fixed block sizes, using the smallest labels on the
left. The inversions satisfy
\[
 \inv(LMR)=\inv(L)+\inv(R)+|R|.
\]
The reading at $M$ pushes a leaf when $L$ is empty. Otherwise it joins the
top two trees of $L$, which requires a successful left reading of height at
least two. If $R$ is nonempty, its first letter follows a descent from $M$.
The root $M$ cannot be consumed by a subsequent join below $M$ in label.
Thus $R$ must be readable on its own and adds its height to the stack.

Let $F(z,u)$ count admissible standardized avoiders by length and stack
height, with $f=[u]F$. Let $G(z,u)$ denote the same sum weighted by the
number of inversions, with $g=[u]G$. The split gives
\begin{align}
 A&=zu+(z/u)(F-1-uf), &F&=1+AF,\\
 G&=AG+(z/u)(G-ug)F+AzF_z.\label{moment}
\end{align}
The three terms in \eqref{moment} count inversions inside $R$, inside $L$,
and from $M$ to $R$. Here $F_z$ is the partial derivative at fixed $u$.
All expressions represent formal series with polynomial coefficients in $u$
after the indicated cancellations.

Multiplying the counting equation by $u$ gives $P(z,u,F)=0$, where
\[
 P(z,u,y)=zy^2-(u+z+zfu-zu^2)y+u.
\]
The series $P_y(z,u,F(z,u))$ equals $-u$ at $z=0$. It determines a unique
formal branch $U(0)=0$ on which this expression vanishes. Put
$Y=F(z,U)$. Differentiating $P(z,u,F)=0$ in $u$ gives $P_u(z,U,Y)=0$.
The three identities yield
\[
 U=zY^2,\qquad 1+zf-2zU=Y^{-1},\qquad Y=1+U^2.
\]
In particular $U=z(1+U^2)^2$ and $f=U(1-U^2)$. Set $t=z^2$ and $W=U^2$,
viewing $W$ as a series in $t$. Then
\[
 W=t(1+W)^4,\qquad
 T(t)=\sum_{m\ge0}|\U_m|t^m=(1+W)^2(1-W).
\]

Rearrange \eqref{moment} so that $G$ has coefficient
$1-A-zF/u=-P_y(z,u,F)/u$. Multiply by $u$ and set $u=U$. This gives
$g=(Y-1)Y^{-2}F_z(z,U)$. Write $B=F_u(z,U)$.
A second differentiation in $u$ gives $zB^2-B/Y+zY=0$. Its solution with
zero constant term is
\[
 B=\frac{Y}{2U}\left(1-\sqrt{\frac{1-3U^2}{Y}}\right).
\]
Using $U'=Y^3/(1-3U^2)$ and $Y'=2UU'$, the chain rule gives
$F_z(z,U)=(2U-B)U'$. Substituting this and $U=zY^2$ into the formula for
$g$ proves the first-moment identity
\begin{align}
 S(t)&=\sum_{m\ge0}t^m\sum_{\pi\in\U_m}\inv(\pi)=\Phi(W),\label{phi}\\
 \Phi(x)&=\frac{(1+x)^{7/2}(1-3x)^{-1/2}-(1+x)^3}{2}.\notag
\end{align}
Both binomial series are expanded at the origin with constant term one.
Division by a series with zero constant term above is justified by the
displayed identities, or by working in formal Laurent series and observing
that the resulting expressions are power series.

\section{The subquadratic estimate}
Write $C_m=[t^m]T$ and $I_m=[t^m]S$. Lagrange inversion applied to
$(1+W)^2(1-W)$ gives, by simplification of the binomial coefficients,
\[
 C_m=\frac{2}{(3m+1)(3m+2)}\binom{4m+1}{m+1}.
\]
This also holds at $m=0$, and in particular $\U_m$ is nonempty for every $m$.

Set $a_k=[v^k]\Phi(v/3)$. We first show $a_k\to0$.
The coefficients of $(1-v)^{-1/2}$ are $c_j=4^{-j}\binom{2j}{j}$.
They lie in $[0,1]$. The ratio $c_j/c_{j-1}=1-1/(2j)$ and the divergence
of the harmonic series imply $c_j\to0$. If $b_j=[v^j](1+v/3)^{7/2}$,
then $|b_{j+1}|\le |b_j|/2$ for $j\ge1$ by the binomial recurrence.
Thus $\sum_j|b_j|<\infty$. For each fixed $j$, $b_jc_{k-j}\to0$ as
$k\to\infty$. The convolution sum tends to zero by splitting it into a
fixed initial segment and the tail bounded by $\sum_{j\ge J}|b_j|$.
Subtracting the polynomial in \eqref{phi} leaves $a_k\to0$.

For $m\ge1$, Lagrange inversion in \eqref{phi} gives
\[
 I_m=\sum_{k=0}^{m}\frac{k}{m}D_{m,k}a_k,\qquad
 D_{m,k}=3^k\binom{4m}{m-k}.
\]
Set $D_{m,m+1}=0$. For $0\le k\le m$ the ratio of successive weights is
$3(m-k)/(3m+k+1)$. Hence
\[
 0\le(k/m)D_{m,k}\le D_{m,k}-D_{m,k+1},\qquad
 \sum_{k=0}^m(k/m)D_{m,k}\le D_{m,0}.
\]
After division by $D_{m,0}$, the part with $k<K$ is bounded in absolute
value by $m^{-1}\sum_{k<K}k|a_k|$, since $D_{m,k}\le D_{m,0}$.
For any $\varepsilon>0$, choose $K$ so that $|a_k|\le\varepsilon$ for
$k\ge K$. The remaining part has absolute value at most $\varepsilon$.
This proves $I_m/D_{m,0}\to0$. The explicit counting coefficient gives
\[
 D_{m,0}=\binom{4m}{m}\le 10m^2 C_m\qquad (m\ge1).
\]
Since $\mathbb E\inv(\Pi_m)=I_m/C_m$, the first assertion of
Theorem~\ref{main} follows.

\section{From inversions to the permuton}
For a fixed permutation of length $N$, let $a_i'$ count the larger letters
to the left of position $i$ and $b_i'$ count the smaller letters to its right.
Counting all smaller letters gives $\pi_i-i=b_i'-a_i'$, so
$\sum_i|\pi_i-i|\le 2\inv(\pi)$. If $(X,Y)$ has law $\mu_\pi$, then
$(X,X)$ has law $\Delta$. Inside the occupied cell of position $i$,
$|X-Y|\le (|\pi_i-i|+1)/N$, and each cell has mass $1/N$. In the
Wasserstein metric with Euclidean cost this coupling gives
\[
 W_1(\mu_\pi,\Delta)\le\frac{2\inv(\pi)}{N^2}+\frac1N.
\]
The right-hand side tends to zero in mean for $\Pi_m$, hence also in
probability by Markov's inequality. The metric $W_1$ metrizes weak
convergence on the unit square. This completes the proof.

\section*{Formalization}
The Lean project represents West's map on permutation words and the measure
for a permutation by its uniform occupied cells. It checks the counting and
moment series identities, the Lagrange coefficient calculation, the
subquadratic bound and convergence in probability in
\texttt{DefantLimit231.lean}. The accompanying \texttt{README.md} identifies
the two theorems and gives commands to reproduce the build and check their
axioms.

\paragraph{Contributions and use of AI.}
The author directed the work of the AI agents. OpenAI models developed the
main argument, wrote the manuscript, and produced the Lean formalization.
Claude models (Anthropic) gave a separate derivation of the subquadratic
estimate for the mean number of inversions and reviewed the proof and the
formalization.

The manuscript is released under
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}. The
accompanying Lean source is released under Apache 2.0.

\end{document}